\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[bookmarks=false]{hyperref}
\usepackage[margin=1in]{geometry}
\allowdisplaybreaks
\title{Elementary Equivalence and Projective Reconstruction of Bounded Convex Domains}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study Feldman's projective reconstruction conjectures for bounded convex sets in the language of betweenness. In every dimension \(n\ge2\), there are continuum many pairwise projectively inequivalent convex bodies sharing a decidable complete betweenness theory. Their boundaries are twice Fr\'echet differentiable everywhere, with uniformly positive and bounded principal curvatures, but are not \(C^2\) at one point. The same result holds for their interiors. In contrast, if two bounded full-dimensional open or closed convex sets share a betweenness theory and either boundary is \(C^2\), then the sets are projectively equivalent.
For \(d\)-minimal expansions determined by a body, the set of standard projective types in its theory is either a singleton or contains a continuous copy of eventual equality. We also establish reconstruction in the o-minimal setting.
\end{abstract}
Feldman's conjectures ask whether elementary equivalence in the pure betweenness language implies projective equivalence for closed and open convex sets~\cite{feldman}. We give counterexamples for both classes and identify a regularity hypothesis that restores reconstruction in the bounded full-dimensional setting. The reconstruction argument uses a pointed version of the classical ellipsoid limit from projective convexity (see Benoist~\cite{benoist}, Section~2, for background). Throughout, projective equivalence is understood as equivalence of the sets themselves, not merely of their boundary germs. Feldman gives the projectivity theorem for betweenness isomorphisms (Theorem~3.4), interior rational cross-ratios (Proposition~9.7), and compact gauge reduction (Proposition~9.29). His Theorem~9.39 proves planar reconstruction for analytic positively curved nonconics. Our positive result applies in every dimension at least two and requires only that one boundary is \(C^2\), with no strict convexity or everywhere positive curvature assumption.

\section{Reconstruction for \(C^2\) convex bodies}
Let \(B(a,x,b)\) mean \(x\in[a,b]\). Suppose that \(K,L\subset\mathbb R^n\), \(n\ge2\), are bounded full-dimensional convex sets, each open or closed, and are elementarily equivalent in the language of \(B\). If the boundary of the closure of either body is \(C^2\), then \(K\) and \(L\) are projectively equivalent. No strict convexity or everywhere positive curvature is assumed.

\paragraph{Reading coordinates.}
Finite convex hulls are definable by iterating segments. For a fixed finite tuple, affine dependence is detected by intersecting the convex hulls of two disjoint nonempty subtuples (separate the signs of an affine dependence). Interior membership is equivalent to lying in the interior of a full-dimensional simplex of points in the body, and simplex interiors are obtained by removing the faces. Thus openness is detected among the two allowed types.

Choose the vertices \(e_0,\ldots,e_n\) of an interior simplex and a point \(o\) in its interior, and rescale the positive homogeneous lifts of its vertices so that \(o=[1:\cdots:1]\) in this basis. The edge point \([e_i+e_j]\) is the intersection of the edge with the join of \(o\) and the opposite face. Positive reals are represented by \([r e_i+e_j]\), ordered along the edge in increasing \(r\). In any triangular face, the joins of \((r,1,0)\) to the third vertex and \((0,s,1)\) to the first vertex meet at \((rs,s,1)\); projection from the second vertex gives the product on edge \(13\). The segment joining \((r,1,0)\) to \((s,0,1)\) meets the join of the first vertex and \((0,1,1)\) at \((r+s,1,1)\), giving the sum by the same projection. Taking \(s=1\) in the first construction transfers a ratio between edges sharing the numerator vertex; permuting the vertices transfers ratios sharing the denominator vertex as well. These moves connect the oriented edges, so both operations return to the chosen edge. The ordered field follows by taking formal differences. Ratios of positive coordinates of an interior simplex point are recovered by projecting to edges from the opposite faces.

For any nonzero vector \(z\) in this interpreted field, select strictly positive vectors \(p,p'\) for which \(z,p,p'\) are independent, and a small \(\delta>0\) such that \(p+\delta z,p'+\delta z\) are strictly positive. Ask for a point \(X\) of the body such that \([p+\delta z]\) lies strictly between \([p]\) and \(X\), and \([p'+\delta z]\) strictly between \([p']\) and \(X\). The two projective lines intersect only at \([z]\). If \(X=[z]\), the strict betweenness tests hold exactly when the original affine-chart functional is positive at \(z\): with that functional denoted by \(\lambda\), the coefficient of \(X\) after affinely normalizing the first relation is \(\delta\lambda(z)/(\lambda(p)+\delta\lambda(z))\). Thus the test defines precisely the positive homogeneous cone over the body. Its closure is given by the usual first-order distance test over the interpreted reals. An invertible matrix and strict positivity of its first coordinate on every nonzero point of the closed cone describe a bounded projective image, obtained by slicing the image cone at first coordinate \(1\). These constructions make existence of an image satisfying any fixed first-order condition in the ordered real field with a body predicate a \(B\)-sentence. In particular this applies to rational finite-set approximations in Hausdorff distance. It also applies to a \(C^2\) boundary, using local graphs in orthonormal frames and the epsilon--delta definitions of the continuous partial derivatives through order two, and to inequalities on curvature computed from these graphs. All such uses are finite first-order formulas. Finally, being projectively an ellipsoid is detected by the sentence asserting that an image of the closure is the unit ball.

\paragraph{Controlled images and degeneration.}
The \(C^2\) hypothesis transfers by the preceding interpretation and is preserved by a projective map of a neighborhood of the closure. We now work with the closures, still denoted \(K,L\). At a point of contact with an enclosing sphere a \(C^2\) convex boundary has second fundamental form at least that of the sphere, so each body has a patch of positive curvature. Such a patch cannot be contained in an affine hyperplane. Choose \(n+1\) affinely independent points in a positive-curvature patch of \(L\), and small rational balls about them such that arbitrary choices from their closures remain independent. Write \(c=\kappa^{1/(n+1)}\), where \(\kappa\) is Gauss--Kronecker curvature. By transfer, for one fixed large integer \(M\) there exist images \(L_j=g_jK\to L\) in Hausdorff distance with \(c_{L_j}\le M\) everywhere and a point with \(c_{L_j}\ge M^{-1}\) in each ball. To see the approximation explicitly, choose rational finite sets converging to \(L\), and for each prescribe a rational Hausdorff error larger than its distance to \(L\) and tending to zero.

Write \(\widehat p=(1,p)\), and let \(A\) be a matrix lifting \(g\) with \(h_p=(A\widehat p)_0>0\) on \(K\). For the unit outer normal \(\nu_p\), put \(\eta_p=(-\nu_p\cdot p,\nu_p)\) and let \(s_p\) be the norm of the spatial part of \(A^{-T}\eta_p\). Then
\[
 c_{gK}(gp)=|\det A|^{-2/(n+1)}\,\frac{h_p}{s_p}\,c_K(p).
\]
Indeed the pullback of the target unit normal by \(Dg\) is \(\nu_p/(h_ps_p)\), and \(|\det Dg|=|\det A|/h_p^{n+1}\). The tangent-area multiplier is therefore \(|\det A|s_p/h_p^n\). The pullback of the second fundamental form is multiplied by \(1/(h_ps_p)\), since the second derivative of \(g\) on a straight tangent line is tangent to the image line. Taking determinants and dividing by the square of the tangent-area multiplier proves the formula.

Choose lifts \(\|A_j\|=1\) and pass to \(A_j\to B_0\). If \(B_0\) is invertible, the boundedness of \(L_j\) excludes a denominator zero on \(K\): a vector with zero first coordinate in the limit of the image cones must vanish. Thus \(B_0\) gives the desired equivalence. Otherwise set \(m_j=\|A_j^{-1}\|\to\infty\); pass to \(A_j^{-1}/m_j\to C_0\), with \(B_0C_0=C_0B_0=0\). Both limiting matrices are nonzero and send the respective closed cones into one another. For \(C_0\), approximate points of \(L\) by points of \(L_j\). The first row of each limit is positive in its source cone interior: it is nonnegative on the cone and cannot vanish identically, since then the entire image of the full-dimensional cone would be zero.

Fix \(p\) in a positive-curvature patch of \(K\) with \(B_0\widehat p\ne0\). Here \(h_p\) is bounded below and \(s_p=O(m_j)\), so the curvature upper bound yields \(a_j=|\det A_j|^{-2/(n+1)}/m_j=O(1)\). Pass to limits of all the points from the rational balls; at least one limit \(q\) satisfies \(C_0\widehat q\ne0\) by independence. Apply the formula to the corresponding \(q_j\), with inverse lift \(A_j^{-1}/m_j\). Its denominator is bounded below, its normal factor is \(O(m_j)\), and its determinant factor is \(|\det A_j|^{2/(n+1)}m_j^2\). Hence \(c_K(g_j^{-1}q_j)\ge b/a_j\) for some \(b>0\), and \(p_*=[C_0\widehat q]\) has positive curvature by continuity. The image under \(C_0\) of the cone over \(L\) lies in the zero set of the first row of \(B_0\), cutting out a supporting face of \(K\) through \(p_*\). A positive-curvature point cannot be the endpoint of a nontrivial boundary segment, by its local positive quadratic lower bound, so the face is \(\{p_*\}\). For any fixed \(y\in\operatorname{int}L\), eventually \(y\in\operatorname{int}L_j\) by convexity and Hausdorff convergence, and \(x_j=g_j^{-1}y\to p_*\) because \(C_0\widehat y\ne0\).

\paragraph{Blow-up.}
Let \(v_j\) be a nearest boundary point to \(x_j\). In orthonormal coordinates \((u,t)\) based at \(v_j\) with \(t\) the inward normal direction, \(x_j=(0,\delta_j)\) with \(\delta_j\to0\). Pass to a convergent subsequence of frames. Scaling \(U=u/\sqrt{\delta_j}\), \(T=t/\delta_j\) gives on bounded regions the epigraph \(T\ge U^THU/2\), with \(H>0\) by continuity of the Hessian at \(p_*\). Uniformly in \(j\) the original bodies lie above \(t\ge b_0|u|^2\) for a fixed \(b_0>0\): locally this follows from positive curvature; away from the contact it follows from compactness and the uniqueness of the limiting support contact. Under the chart change \(V=U/(1+T)\), \(S=T/(1+T)\), the part with \(T\to\infty\) therefore approaches only \((0,1)\). This point is attained in the limit by taking a fixed small inward normal step before rescaling. The normalized bodies converge in Hausdorff distance to the ellipsoid \(V^THV/2\le S(1-S)\); the centers \(x_j\) map to the fixed point \((0,1/2)\).

The map from the normalized body to \(L_j\) matches this interior point to \(y\). After centering both, it has the form \(z\mapsto D_jz/(1+\ell_j z)\). Both bodies contain uniform balls about their centers and lie in uniform bounded balls. Positivity of the denominator on the inner ball bounds \(\ell_j\), and boundedness of the image of that ball bounds \(D_j\). Applying the same argument to the inverses bounds \(D_j^{-1}\). The limiting projective map along a subsequence is invertible, and bounded images exclude denominator zeros on the limiting ellipsoid. Thus \(L\) is an ellipsoid up to projectivity; the unit-ball image sentence implies the same for \(K\). Since the original bodies have the same open/closed type, the resulting map gives the claimed equivalence in either case.

\section{Counterexamples with a single failure of \(C^2\) regularity}
\label{sec:lacunary-counterexamples}

For every \(n\geq2\) we construct compact convex bodies with nonempty interior, with \(C^{1,1}\) boundary twice Fr\'echet differentiable everywhere and \(C^3\) except at a single point. Their principal curvatures are bounded above and bounded away from zero. In each dimension there are continuum many pairwise nonprojectively equivalent such bodies with a common decidable complete betweenness theory; the same assertion holds for their interiors, with a possibly different common theory. Their betweenness automorphism groups are trivial.

\subsection{The lacunary encoding}
Let \(T_0=16\), \(T_{j+1}=T_j^{j+2}\), \(R_j=\sum_{i<j}T_i\), and for a binary sequence \(a\) put
\[
 X_a=\left\{\sum_{j\in F}(1-2a_j)T_j:F\subseteq\mathbb N\text{ finite}\right\}.
\]
We have \(R_j<T_j/8\), and \((1+R_j)^D=o(T_j)\) for every fixed \(D\): for \(j\geq1\), \(R_j\leq 2T_{j-1}\) and \(T_j=T_{j-1}^{j+1}\). The largest nonzero term of any sum with coefficients in \(\{-2,-1,0,1,2\}\) dominates all lower terms. In particular every \(s\in X_a\) has the unique form \(s=\sum_j(c_j-a_j)T_j\) with \(c\) differing from \(a\) at only finitely many positions. Distinct elements have distance at least \(16\), since their difference has coefficients in \(\{-1,0,1\}\) and its highest nonzero term has modulus at least \(T_j-R_j\). Write \(a\,E_0\,c\) for finite difference. Changing the sign of a digit replaces its two choices \(\{0,d\}\) by \(\{0,-d\}=\{0,d\}-d\); thus
\[
 X_c=X_a-\sum_j(c_j-a_j)T_j\qquad (c\,E_0\,a).
\]
Also \(T_j\in X_a\) exactly when \(a_j=0\), by highest-term dominance. It follows that \(X_b=X_a+t\) implies \(b\,E_0\,a\): since \(0\in X_b\), write \(-t=\sum_j(c_j-a_j)T_j\) and deduce \(X_b=X_c\), hence \(b=c\). This argument also shows that the only translation preserving \(X_a\) is zero.

\subsection{Construction and boundary regularity}
Put \(m=n-1\), let \(e=(1,0,\ldots,0)\in\mathbb R^m\), and define
\[
 P(v)=2+\frac{1}{4m^2}\sum_{i=1}^{m}(v_i+i v_i^2),
 \qquad b(v)=(\max\{1-|v|^2,0\})^4 P(v).
\]
The polynomial \(P\) is positive on the closed unit ball, and \(b\) is \(C^3\). Its Hessian at zero is diagonal with distinct entries \(-16+i/(2m^2)\), and every gradient component at zero is \(1/(4m^2)\). Therefore an orthogonal transformation preserving \(b\) is the identity: it must preserve the individual Hessian eigenspaces and then fix the nonzero gradient components on each. Choose a positive rational \(\epsilon\) with \(\epsilon\sup_v\|\nabla^2 b(v)\|<1\), which can be done effectively using coefficient bounds on the unit ball. Set
\[
 u_a(x)=\epsilon\sum_{s\in X_a}b(x-se),\qquad
 f_a(x)=|x|^2+u_a(x).
\]
The closed supports are pairwise separated, so the sum is locally finite and \(u_a\), its gradient, and its Hessian are bounded. Moreover
\(I\leq \nabla^2 f_a\leq3I\).
Define \(K_a\) as the closure of the image of \(z\geq f_a(x)\) under
\[
 (x,z)\longmapsto \left(\frac{x}{1+z},\frac{z}{1+z}\right).
\]
The positive projective denominator preserves convexity, and \(z\geq |x|^2\) makes the image bounded with only one added point \(p_\infty=(0,1)\): a sequence escaping every bounded set in the epigraph has \(z\to\infty\) and \(|x|/(1+z)\leq \sqrt z/(1+z)\to0\). The interior is nonempty. Away from \(p_\infty\) the boundary is the image of the \(C^3\) graph of \(f_a\).

Use the projective chart \(X_n=1\) around \(p_\infty\); in this chart the finite boundary is given by \(y=x/f_a(x)\), \(h=1/f_a(x)\). On each ray, \(r/f_a(r\theta)\) is strictly decreasing for sufficiently large \(r\), uniformly in \(\theta\), because \(r\partial_r f_a-f_a=r^2+O(r)\). Its limit is zero and its values at any fixed sufficiently large radius are bounded below by a positive constant. Thus the boundary near \(p_\infty\) is a graph \(h=h(y)\) on a ball, with \(h(0)=0\).
Write \(f=f_a(x)\), \(g=\nabla f_a(x)\), \(H=\nabla^2 f_a(x)\),
\(D=x^Tg-f\), and \(M=I-xg^T/D\). For \(y\neq0\) in this chart, \(D_xy=M^{-1}/f\), and differentiation gives
\[
 \nabla_y h=g/D,\qquad
 \nabla_y^2 h=(f/D)M^T H M .
\]
Here \(D=|x|^2+O(|x|)\), \(f=|x|^2+O(1)\), \(g=2x+O(1)\), and
\(M=I-2xx^T/|x|^2+O(|x|^{-1})\). Directly, \(h=|y|^2+O(|y|^4)\) and \(\nabla h=2y+O(|y|^2)\). Thus \(h\) is differentiable at zero, its gradient is differentiable there with Hessian \(2I\), and its Hessian is uniformly bounded and uniformly positive definite in a neighborhood of zero. The gradient is Lipschitz there by the one-dimensional mean-value theorem along line segments (subdivide any segment through zero). Along a sequence of centers \(x=se\), \(|s|\to\infty\), \(H=2I+\epsilon\nabla^2b(0)\), and \(M\to I-2ee^T\). The limiting Hessian differs from \(2I\). Consequently the graph is not \(C^2\) at zero. The tangent hyperplane there is \(X_0=0\).

For clarity, the pointwise curvature bounds persist in the bounded affine chart. Under a projective coordinate change \(F\) smooth on a graph neighborhood, the second directional derivative \(D^2F(v,v)\) is a scalar multiple of \(DF(v)\) for every vector \(v\), as follows by differentiating along the straight line in direction \(v\). Consequently this term has zero normal projection for tangent \(v\). The scalar converting the old normal component into the new one under \(DF\) is nonzero and has constant absolute bounds on compact subpatches, as do the singular values of \(DF\) and its inverse. The sign of the second form with inward normal follows from convexity. The local graph formulas, including at zero, bound its principal curvatures in both directions because the metric coefficients and gradients are bounded and the graph Hessian has the stated two-sided bounds. Combining the pole patch with finitely many compact subpatches away from the pole gives the claimed global bounds.

\subsection{Projective classification}
In homogeneous coordinates \([X_0:x:X_n]\), the only projective quadric containing a relatively open piece of \(\partial K_a\) is
\[
 Q:\quad X_0X_n=|x|^2.
\]
Indeed the seams of the locally finite bumps and the pole have empty relative interior, so a boundary patch contains an open piece of either the undisturbed paraboloid or an interior bump graph. Substitution of \(z=|x|^2\) into a polynomial of degree at most two shows that one vanishing on an undisturbed patch is a multiple of \(z-|x|^2\). On an interior bump the function \(f_a\) is a polynomial of degree ten. Write the polynomial defining a candidate quadric as \(A z^2+L(x)z+S(x)\), with \(L\) affine and \(\deg S\leq2\). Substituting \(z=f_a(x)\) yields a polynomial identity; comparing degrees first gives \(A=0\), then \(L=0\), then \(S=0\).

Any projectivity between two of the bodies therefore preserves \(Q\), the sole non-\(C^2\) point, and its tangent plane \(X_0=0\). In the chart \(X_0=1\) it is affine. Fixing the direction of the pole implies that its \(x\)-coordinate has no \(z\)-term. Writing \(x'=Ax+w\) and substituting \(z=|x|^2\) in \(z'=|x'|^2\) gives
\[
 x'=\lambda Ux+w,\qquad
 z'=\lambda^2 z+2\lambda w\cdot Ux+|w|^2
\]
with \(U\) orthogonal and \(\lambda>0\): specifically \(A^TA=\lambda^2 I\) by comparison of quadratic terms. The components of the set where the boundary graph is off \(Q\) project onto open unit balls with centers \(se\). Such balls map to such balls, forcing \(\lambda=1\). Comparison of the bump functions at any matched pair of centers forces \(b(Uv)=b(v)\), hence \(U=I\). The center at zero maps to a center, so \(w=te\). Conversely, if \(X_b=X_a+t\), the displayed transform with \(w=te\), \(\lambda=1\), \(U=I\) takes \(K_a\) onto \(K_b\) and preserves their betweenness. It extends over the pole because it is an invertible projective transformation fixing that point.

A projectivity between the bounded interiors extends over the compact closures: if a boundary point mapped to the hyperplane at infinity in the bounded chart, so would a limit of images from the interior in the projective topology, which is impossible for a bounded image. Betweenness isomorphisms between the open or closed full-dimensional convex domains are restrictions of projective maps by Feldman's isomorphism theorem. Examination of the preceding translations now gives, for both open and closed bodies, isomorphism precisely for \(a\,E_0\,b\), and trivial automorphism groups.

\subsection{Real quantifiers and the finite automaton}

We first record a polynomial bound valid even with real coefficients. Let \(P\) be a vector of real polynomials in \(k\) variables of total degree at most \(d\), evaluated at \(s\in X_a^k\). Form a finite list \(\mathcal D(P)\) of \(P\) and all its iterated divided directional derivatives \(D_v^i/i!\) with \(v\in\{-1,0,1\}^k\) and total order at most \(d\). Two properties hold: nonzero \(P(s)\) have norms bounded below by a positive constant depending on \(P\); and every limit of directions \(P(s)/\|P(s)\|\) is the direction of some nonzero \(Q(t)\) with \(Q\in\mathcal D(P)\), \(t\in X_a^k\). Prove both by induction on \(d\), the constant case being immediate. Encode \(s\) as the finite digit sum \(\sum_j T_j v_j\). Remove the highest digit as long as removing it leaves \(P(s)\) unchanged, which preserves membership in \(X_a^k\). If the remaining highest indices stay bounded (including the empty sum), only finitely many evaluations occur. Otherwise pass to a subsequence where the highest indices \(j\) tend to infinity. Put \(t=s-T_jv_j\), \(Q_i=D_{v_j}^iP/i!\); Taylor's formula gives \(P(s)=\sum_iT_j^iQ_i(t)\). There is a nonzero positive-order term because removal changed the value. Along a further subsequence fix \(v_j\) and the highest nonzero order \(i\geq1\). By induction the norm of \(Q_i(t)\) is bounded below, while all \(\|Q_\ell(t)\|\) are \(O((1+R_j)^d)=o(T_j)\). Thus \(T_j^iQ_i(t)\) dominates the sum and the norms diverge. The normalized directions have the same limiting values as the normalized directions of \(Q_i(t)\), to which the inductive direction statement applies. The list is closed under these further derivatives within the total-order bound. Applying the subsequence argument to a hypothetical sequence of nonzero values tending to zero proves the norm bound as well.

View \(X_a\) as a discrete sort with inclusion into the real sort. Both \(K_a\) and its interior are definable in this two-sorted expansion of the real field: on the support balls use the single center satisfying \(|x-se|<1\), and elsewhere set \(u_a=0\). The interior is the image of the strict epigraph; the closed body includes the one additional point. Segment betweenness is expressible by real quantifiers. To eliminate real quantifiers from a translated formula, take an innermost real quantifier \(\exists x\), allowing discrete quantifiers within its scope. Fix the remaining real parameters, and write the coefficient vector in \(x\) of each polynomial atom as \(P(s)\). Include all discrete variables, free or bound, as components of \(s\), after renaming bound variables to be distinct. Let \(Z\) be the union of real roots over nonidentically-zero polynomial atoms and all discrete tuples. Each element of \(\overline Z\) is a root of a nonzero polynomial obtained by evaluating a coefficient vector from one of the lists \(\mathcal D(P)\) at some discrete tuple. Indeed along roots tending to that point, fix the atom by passing to a subsequence, normalize its coefficient vector and take a convergent subsequence on the unit sphere. The limit polynomial is nonzero and vanishes at the point, and the direction property identifies it with a normalized evaluation from the list. Any real parameter values are permitted in this argument.

On each component of \(\mathbb R\setminus\overline Z\) all original polynomial signs are constant for every discrete assignment, hence the formula under \(\exists x\) has constant truth value there. The identically zero atoms cause no exception. We can consequently restrict the existential search to a finite list of types of candidate: roots from the derivative lists, midpoints of pairs of such roots, roots plus or minus one, and zero. Indeed these candidates contain \(\overline Z\) and meet each bounded or unbounded complementary interval by using its finite endpoints, or using zero if the complement is the whole line. Extra candidate points cause no change because the original formula is tested at each candidate.

Formally choose the types, atom and derivative-list entries, and indices of the distinct real roots by finite disjunction, with fresh discrete variables for root-parameter tuples. Existence and uniqueness of each indexed root is first-order in the real closed field with the remaining real and discrete variables treated as field parameters. So is the statement that any given atom holds at the resulting candidate. Apply effective real closed field quantifier elimination to each of these statements before rebuilding the Boolean operations and original discrete quantifiers; uniqueness of the candidate for a fixed outside tuple justifies using it consistently across the rebuilt formula. This removes \(\exists x\) without changing the scope of any former discrete quantifier. Negation handles universal real quantifiers. Iteration reduces sentences to discrete quantification and signs of rational-coefficient polynomials.

Encode each discrete variable by its characteristic word of a finite subset of \(\mathbb N\), using one extra bit per position. For each polynomial atom clear positive denominators and use the list of iterated divided derivatives from above, which have integer coefficients by the binomial formula. A finite-state machine can compute the signs of all list entries on the partial digit sum. Indeed after adding \(T_jv\) the value of each entry is the Taylor polynomial in \(T_j\), whose coefficients are old evaluations of list entries. For all sufficiently large \(j\), the sum of the absolute values of the coefficients is less than \(T_j\) uniformly in the bits: it is bounded by \(C(1+2T_{j-1})^d<T_j\) for an effectively computed integer \(C\). The eventual threshold is effective, for instance use \(1+2T_{j-1}\leq 3T_{j-1}\) and choose \(j\geq d\) with \(T_{j-1}>C3^d\). The leading nonzero coefficient has modulus at least one and determines the next sign, since the sum of all lower terms has modulus less than \(T_j\) times the preceding power; the all-zero case gives sign zero. Thus the next signs follow from the previous signs and current bits. The finitely many earlier stages can be computed using finitely many possible input prefixes. Once the masks are all zero, signs are constant. The conditions of finite support and of having the specified eventual sign are expressible in monadic second-order logic on the successor chain: finite support means all bits zero beyond some position, and the finite automaton run can be encoded by one set per state. Quantification over the discrete sort becomes quantification over these finite masks. By the effective B\"uchi theorem and determinization to deterministic Muller automata, for every betweenness sentence \(\sigma\) the language
\[
 W_\sigma=\{a:K_a\models \sigma\}
\]
is recognized by an effectively constructed deterministic Muller automaton. The same holds for the interior. Each language is \(E_0\)-invariant by the projective classification.

\subsection{A common theory}

Call an infinite binary word recurrent for all finite words if every finite binary word occurs in it infinitely often. Every \(E_0\)-invariant language recognized by a deterministic Muller automaton has a constant truth value on such words. Complete the automaton if necessary using a rejecting sink, and choose any reachable terminal strongly connected component \(C\). Replace an initial block of the input by a word taking the initial state into \(C\), which is allowed by \(E_0\)-invariance. For each state \(q\in C\) there is a finite word that forces a visit to \(q\) starting from every state of \(C\): append a path from the current image of an as yet untreated initial state to \(q\) and repeat until each initial state has visited \(q\) during the word. A visit already secured survives every further append. Since each such word occurs infinitely often in the remaining input, the infinitely visited states are exactly \(C\). Acceptance is therefore equivalent to \(C\) belonging to the Muller acceptance family. This also gives a decision procedure for the common theory using the effective translation from \(\sigma\).

For an explicit inequivalent pair take the concatenation, in order of increasing length, of the lists of all binary words of each length, and its bitwise complement. Both are recurrent for all finite words and they differ everywhere. More generally insert one free bit after each length-list. This continuously embeds all binary sequences into words recurrent for all finite words and preserves and reflects finite difference. Since each \(E_0\)-class is countable, the resulting family has continuum many distinct projective types. This proves the counterexample assertions for both compact bodies and their interiors.

\section{A dichotomy for definably tame bodies}
\label{sec:dminimal}
Write \(L\equiv_B K\) for agreement on all first-order sentences in the betweenness language, and write \(aE_0b\) for eventual equality of \(a,b\in 2^{\mathbb N}\). All bodies in this section are full-dimensional compact convex subsets of \(\mathbb R^n\), \(n\ge2\). The same conclusions hold for their interiors by interpreting the closure in the real coordinates read from an interior frame. For background on constructibility in \(d\)-minimal structures see \cite{fornasiero}; the fusion below is of Glimm--Effros type \cite{hkl}. We use the following consequence of the coordinate construction above: a first-order condition, with rational constants, on the image under the projectivity moving a variable ordered interior projective frame to a fixed rational frame can be expressed in the betweenness language. This applies to the image of any parameter-free definable relation and its relative closure. Membership in an affine chart and boundedness of the image can be imposed by requiring that the homogeneous denominator stay strictly positive on the compact affine section of the source cone.

\paragraph{Dichotomy.}
Suppose that the expansion \((\mathbb R,<,+,\cdot,K)\) is \(d\)-minimal: a definable subset of the line is a union of an open set and finitely many discrete sets, with a finite bound on their number uniform in any given definable family. Then either every standard body \(L\equiv_B K\) is projectively equivalent to \(K\), or there is a Hausdorff-continuous injection \(a\mapsto L_a\), \(a\in2^{\mathbb N}\), such that
\[
 L_a\equiv_B K,\qquad
 L_a\simeq_{\rm proj}L_b\quad\Longleftrightarrow\quad aE_0b.
\]
No definability hypothesis is imposed on \(L\). Only standard bodies, not nonstandard models of the complete theory, are being counted.

\subsection{Local closedness and witnesses}
In a \(d\)-minimal expansion, a definable set in Euclidean space with empty interior is nowhere dense. For the line this follows from the definition. In the induction step, if a definable set \(A\) is dense in an open box \(U\times I\), then for every rational interval \(J\subset I\) the set of \(x\in U\) with \(A_x\cap J\ne\varnothing\) is dense and, by induction, has dense interior. The Baire category theorem gives a residual set of \(x\) with \(A_x\) dense in \(I\). Such a fiber contains an interval. Since there are countably many rational intervals, for some fixed subinterval the definable set of \(x\) whose fiber contains it is nonmeagre, hence has interior by induction. This proves the assertion.

For a nonempty definable \(A\), let \(d\) be the largest dimension of a coordinate projection of \(A\) with interior. For any projection \(\pi\) onto \(d\) coordinates, outside a meagre subset of the base every one-coordinate projection of \(A_x\) in the remaining coordinates has empty interior. Otherwise some fixed rational interval would be contained in such a projection on a nonmeagre definable set of \(x\), contradicting the maximality of \(d\). The zero-dimensional base is a singleton. By \(d\)-minimality each of those one-coordinate projections has a uniform finite bound on its rank under successive removal of relatively isolated points. Indeed a union of \(N\) discrete subspaces has rank at most \(N\): around a point of one subspace, the punctured neighborhood lies in the other \(N-1\), so induction bounds the point's rank. The product of finitely many finite-rank spaces again has finite rank; in each coordinate choose a neighborhood in which every other point has lower rank than the specified point, and use the sum of ranks in the product. This bound passes to arbitrary subspaces. Thus the same generic uniform finite bound holds for \(A_x\).

Let \(r(A)\) be the maximum, over the finitely many projections to \(d\) coordinates, of the least finite bound on the rank of \(A_x\) outside a meagre set. If \(Y\subset A\) is definable and relatively nowhere dense, then for generic \(x\), \(Y_x\) contains no relatively isolated point of \(A_x\). To see this, for each rational box \(V\) in the fiber coordinates consider the definable set of \(x\) for which \(A_x\cap V\) is a singleton in \(Y_x\). If this set were nonmeagre it would contain an open box \(U'\); then \(A\cap(U'\times V)\) would be a nonempty relatively open part of \(A\) lying in \(Y\), a contradiction. Taking the countable union of the exceptional bases proves the assertion. Hence either \(\dim Y<d\), or \(\dim Y=d\) and \(r(Y)<r(A)\). In particular the pair \((d,r(A))\) strictly decreases lexicographically at any nonempty relatively nowhere-dense remainder.

Every definable dense subset \(D\) of a definable \(A\) contains a relatively open dense subset of \(A\). In each nonempty relatively open box piece of \(A\), take a projection of maximal dimension and choose a rational fiber box whose intersection with the fiber is a singleton over a nonmeagre set of base points. Such a box exists by the generic finite-rank assertion and the Baire theorem on a nonempty open part of the projection. Its definable base has interior. This gives a graph of a definable function over an open box. It is continuous on a smaller open box: the boundaries of the inverse images of the countably many rational open boxes of the range are nowhere dense. For an individual definable subset of the base its boundary has no interior, since the subset and its complement cannot both be dense in an open box by the first assertion. Off the union of these boundaries the function is continuous, so its definable discontinuity set has no interior and is itself nowhere dense. On the resulting relatively open graph piece, \(D\) projects to a definable dense set of the base, which has interior. Applying this in every box gives the desired dense relatively open subset.

Apply this assertion with \(D=A\) and ambient set \(\overline A\), then repeat on the remaining subset of \(A\). The rank decrease proves that every definable set is a finite union of locally closed sets. The construction uses only closure, relative interior and difference. Applied to parameter-free \(B\)-definable subsets of \(K^k\), it uses only the corresponding \(B\)-definable operations: an interior frame expresses each operation in the real coordinates, and its truth is independent of that frame. In particular the closed sets occurring in the decomposition are themselves parameter-free \(B\)-definable on \(K\).

Let \(R\subset K^{k+1}\) be parameter-free \(B\)-definable, and let \(P\subset K^k\) be its projection. Write \(R=\bigcup_{i=1}^h(F_i\setminus G_i)\) with \(F_i,G_i\) closed and \(B\)-definable. There is a finite partition of \(P\) into locally closed \(B\)-definable pieces \(S=A\setminus B'\), with \(A,B'\) closed, such that for each compact subset \(C\) of \(S\) there is a \(\delta>0\) for which every \(x\in C\) admits \(i,y\) with
\[
 (x,y)\in F_i,\qquad \operatorname{dist}((x,y),G_i)\ge\delta.
\tag{*}
\]
Here distance to the empty set is infinite. Indeed, for a remaining definable \(P_0\subset P\), take the relative interior \(U_0\) of \(P_0\) in \(\overline{P_0}\); it is dense in \(P_0\) and locally compact. The compact projections
\[
 P_m=\bigcup_{i=1}^h\pi\{(x,y)\in F_i:
       \operatorname{dist}((x,y),G_i)\ge 1/m\}
\]
increase to \(P\). The union of the relative interiors of \(P_m\cap U_0\) is dense in \(U_0\) by the Baire theorem. This union is parameter-free \(B\)-definable: its defining condition is the existence of a neighborhood in \(U_0\) with one positive witness margin throughout. The existence of a positive margin is invariant under a change of frame by uniform continuity in both directions on the compact coordinate domains. The union is relatively open in \(U_0\), hence locally closed, and a finite subcover gives \((*)\) for each compact subset. The remainder is relatively nowhere dense in \(P_0\), and rank descent terminates the process. One can take \(A=\overline S\), \(B'=A\setminus S\).

\subsection{A residual space of actual models}
Let \(\mathbb P=\mathbb{RP}^n\) and \(G=\operatorname{PGL}_{n+1}(\mathbb R)\). Associate to \(K\) the record \(z(K)\) consisting of its body and the closures of all its parameter-free definable relations, indexed by formulas with their ordered lists of free variables. The coordinate for a formula in \(k\) variables is the compact hyperspace of \(\mathbb P^k\), with the empty set an additional isolated point. For \(k=0\) use the two truth values. The record space is a countable product of compact metrizable spaces, and \(G\) acts continuously. Set \(Z=\overline{Gz(K)}\). Let \(U\subset Z\) consist of records whose body stays inside the fixed affine chart and has nonempty interior; this is relatively open. Near any such record, compactness gives a common bounded affine region, and a limit body is convex because all sufficiently close orbit bodies are convex in that same chart. The relation coordinates are subsets of the respective powers of the body.

If \(L\equiv_B K\), then \(z(L)\in U\) and the orbit of \(z(L)\) is dense in \(Z\). To prove this, approximate a given finite list of relation closures of \(L\) and its body by finite rational nets, recording empty coordinates separately. Choose an interior rational frame of \(L\), and express the finite approximations by a sentence about the image taking a variable frame to this fixed frame. The sentence transfers to \(K\); varying the accuracy places \(z(L)\) in the orbit closure. Interchanging \(K,L\) gives equality of the closures.

For each formula \(\varphi\), fix a finite closed-difference decomposition of its interpretation on \(K\). For \(z\in U\), let \(V_\varphi(z)\) denote the set read by applying the same finite operations to the closed coordinates of \(z\). Include a formula \(\lambda_\varphi\) for the closure of the relation of \(\varphi\). On actual orbit records, \(V_{\lambda_\varphi}\) equals the recorded closed coordinate of \(\varphi\).

Every finite Boolean identity valid on the orbit between these closed-difference expressions is valid on a dense \(G_\delta\) subset of \(U\). Indeed, failure is expressed by a point belonging to finitely many closed coordinates and avoiding finitely many others, after expanding to a finite disjunction. Use a positive lower bound \(1/r\) on the distances in the avoidance conditions. For each \(r\) this defines a relatively closed set of failing records; compactness supplies a limiting point. These closed sets are nowhere dense because they miss the dense orbit. Coordinate substitutions and dummy variables are handled by taking inverse images under continuous coordinate maps. For atomic equality and betweenness, the required closed sets depend continuously on the body: equality uses repeated coordinates, and betweenness uses the affine segment parametrization by the endpoints and a parameter in \([0,1]\). Thus the residual conditions include the correct atomic relations, Boolean connectives, equality of \(V_{\lambda_\varphi}\) to the recorded closure coordinate, and the correct zero-variable truth values.

It remains to impose existential quantifiers. Let \(P=\exists y\,R\); use the decompositions above and impose their Boolean identities, including \(R\Rightarrow P\). For each piece \(A\setminus B'\) of \(P\) and each \(l,m\ge1\), define \(C_{l,m}\) by the condition on the recorded closed sets
\[
 x\in A,\quad \operatorname{dist}(x,B')>1/l
 \quad\Longrightarrow\quad
 \exists i,y:\ (x,y)\in F_i,\ 
       \operatorname{dist}((x,y),G_i)\ge 1/m .
\tag{**}
\]
The condition is relatively closed in \(U\): approximate any \(x\) in the limiting \(A\) by \(x_j\in A_j\); the strict antecedent holds eventually, and a subsequence of witnesses survives with its weak distance inequality. Empty coordinates cause no difficulty because the empty set is isolated.

For each \(l\), the union over \(m\) of the interiors of \(C_{l,m}\) is dense. Fix an orbit record \(z(M)\in U\) and an interior rational projective frame \(p\) of \(M\). At \(z(M)\), \((*)\) supplies \(1/m_0>0\) for the compact set cut out by \(x\in A\), \(\operatorname{dist}(x,B')\ge1/(2l)\). There is a formula \(\theta(p')\) stating that the projectivity moving \(p'\) to \(p\) is permitted on the body and that in these coordinates this strengthened implication with margin \(1/m_0\) holds. It uses only rational constants and the relation formulas. The point \(p\) belongs to the closed \(\theta\)-coordinate of \(z(M)\). For any sequence of orbit records \(z(M_j)\) tending to \(z(M)\), convergence of this coordinate yields actually satisfying \(p'_j\to p\): choose nearby points in the closures first, then approximate them by satisfying points. The projectivities taking \(p'_j\) to \(p\) tend to the identity uniformly on the common bounded chart region. Consequently the distance thresholds \(>1/l\) in the original chart imply \(\ge1/(2l)\) in the moved chart for large \(j\), and margins \(\ge1/m_0\) there imply \(\ge1/(2m_0)\) in the original chart. Thus all sufficiently close orbit records satisfy \(C_{l,2m_0}\). If no neighborhood had this property, a convergent sequence of violating orbit records would contradict the argument. Closedness and density of the orbit then place an entire neighborhood in \(C_{l,2m_0}\), as desired.

Intersect these dense open unions over \(l\), over the pieces and over formulas, and also intersect the residual Boolean and atomic conditions. The resulting dense \(G_\delta\) set \(Y\subset U\) consists of actual records \(z(L)\), \(L\equiv_B K\). Indeed, each \(x\in A\setminus B'\) has strictly positive distance to \(B'\), so \((**)\) supplies a witness. Induction on formulas now proves that the sets read as \(V_\varphi\) are precisely the actual truth sets. The closure formula \(\lambda_\varphi\) then shows that each recorded component is the actual closure. This induction uses the already-read coordinates rather than recursively expanding the auxiliary decomposition formulas.

\subsection{The eventual-equality embedding}
Assume that there are two projective types of standard bodies with this theory. Their disjoint orbits are both dense in \(Z\), so every compact subset of the orbit of \(z_0=z(K)\) is nowhere dense. Choose increasing symmetric compact sets \(D_j\) exhausting \(G\), each containing the identity, and express \(Y=\bigcap_j W_j\) with the \(W_j\) relatively open dense in \(U\). At level \(j\) construct group elements \(g_s\), indexed by binary words \(s\) of length \(j\), and an open neighborhood \(V_j\) of \(z_0\), with every \(g_sV_j\subset U\). Begin with \(g_{\varnothing}=1\) and \(\overline{V_0}\subset U\). The set of points of \(V_j\) whose images under all \(g_s\) lie in \(W_j\) is open dense. Choose in it an orbit point \(x=h_0z_0\), and choose another orbit point \(x'=h_1z_0\) in the same set outside
\[
 \bigcup_{|s|=|t|=j} g_t^{-1}D_jg_s x.
\]
Each excluded set is compact and nowhere dense. Set \(g_{si}=g_sh_i\). By compactness of \(D_j\) and continuity, choose \(V_{j+1}\) small enough that \(g_{si}\overline{V_{j+1}}\) lies in \(g_sV_j\cap W_j\), has diameter less than \(2^{-j}\), and any two new pieces with different last digits are disjoint after applying any element of \(D_j\) to one of them. The last assertion follows from the choice of \(x'\) and symmetry of \(D_j\).

Nested pieces supply a continuous injection into \(Y\). Infinitely many differing digits exclude every fixed element of \(G\) from sending one limit to the other. If two branches agree past level \(r\), their later right factors are identical, so their limits are carried to one another by \(g_{b|r}g_{a|r}^{-1}\). Projection to the body coordinate is injective on actual records; any projectivity between two bodies transports their entire actual records. Within the affine chart, continuity of this body coordinate is Euclidean Hausdorff continuity. This proves the dichotomy.

\subsection{A gauge criterion}
Let \(\mathcal F(K)\) be the space of ordered interior projective frames and let \(H\) be the group of projective automorphisms of \(K\). Under the dichotomy hypothesis, the projective type is unique if and only if there are a nonempty parameter-free \(B\)-definable subset \(D\subset\mathcal F(K)\) and a compact \(C\subset\mathcal F(K)\) with \(D\subset HC\).

For sufficiency, which does not use \(d\)-minimality, choose a frame in the corresponding \(D\) of any \(L\equiv_B K\). Send it to a sufficiently near rational frame \(p\), so the projectivity is permissible on the closed body. Transfer finite rational approximations to this chart image, each time requiring a frame from \(D\) of \(K\) to be sent to \(p\). Correct the resulting sequence of source frames by automorphisms of \(K\) to lie in \(C\); this correction does not change the images of \(K\). A subsequence of corrected frames converges to a valid frame, so the associated projectivities converge to an invertible projectivity. Its denominator cannot vanish on \(K\): the images remain uniformly bounded, whereas an invertible limit with a zero denominator would send the corresponding point out of the affine chart. The limiting image is the prescribed chart image of \(L\).

Conversely, if the type is unique, \(Y\) is contained in \(Gz(K)\). Express \(G\) as a countable union of compact sets. Since \(Y\) is residual, some compact \(J\subset G\) has \(Jz(K)\) containing a nonempty relatively open part of \(U\). Choose an orbit record there with an interior rational frame \(p\). Shrink this neighborhood and choose a basic neighborhood \(V\) expressed by finitely many rational coordinate tests, with \(\overline V\subset U\cap Jz(K)\) and \(p\) interior in every body in \(\overline V\). The latter is possible by stability of strictly interior points under Hausdorff convergence of convex bodies. Let \(D\) consist of frames whose projectivity to \(p\) is permitted and sends \(z(K)\) into \(V\). The finite tests make \(D\) parameter-free \(B\)-definable, and \(D\ne\varnothing\). If such a projectivity is \(g\), then \(gz(K)=hz(K)\) for some \(h\in J\), so \(h^{-1}g\in H\). The frames \(h^{-1}p\) for \(h\in J\) with \(hz(K)\in\overline V\) form a compact subset of the frame space and supply \(C\). This finishes the criterion.

The only use of \(d\)-minimality was in obtaining the finite closed-difference decompositions and the finitely many witness-margin pieces. Thus these two hypotheses on the parameter-free betweenness relations suffice on their own.

\subsection{Reconstruction under o-minimal definability}
If \(K\) is definable with real parameters in an o-minimal expansion of the real field, then \(L\equiv_B K\) implies \(L\simeq_{\rm proj}K\), with no definability assumption on \(L\).

To prove this, consider the orbit \(\mathcal O\) of bounded affine images of \(K\) under projectivities. Let \(T\) consist of one definably selected representative among the matrices of norm one with positive denominator on \(K\) for each image. The equivalence relation of having identical image is definable in the o-minimal expansion. A selector depending only on each fiber can be obtained coordinate by coordinate: first make the coordinate bounded by a fixed definable increasing bijection; in a nonempty one-dimensional definable set select its infimum if attained, and otherwise the midpoint of its leftmost nonempty interval. Repeat on the remaining fiber. This is a definable uniform construction. For \(u\in\mathbb R^n\) the support evaluation \(h_u(A)=\max_{x\in K} u\cdot g_Ax\) is definable and continuous on \(T\), and these evaluations separate its points. Continuity follows from uniform convergence of \(g_{A'}\) on \(K\) as \(A'\to A\) in \(T\).

Put \(d=\dim T\). Finitely many support evaluations together give a map \(H_0\) with \(\dim H_0(T)=d\). To see this, start in an open parameter box of a \(d\)-dimensional cell of \(T\). If \(r<d\) evaluations already form the first \(r\) local coordinates, fix their values and choose two points distinguished by a further evaluation. A coordinate-parallel segment with a difference of endpoint values then exists in the residual coordinates, and the difference persists on perturbing its endpoints in parallel. By definable piecewise \(C^1\) regularity, a generic parallel segment meets the exceptional set in finitely many points, so the chosen evaluation has a nonzero derivative in that coordinate at a smooth point. The inverse function theorem promotes this evaluation to a new coordinate on a smaller open box. Iterate, with the case \(d=0\) immediate.

The graph of \(H_0:T\to\mathbb R^d\) has frontier of dimension less than \(d\) by o-minimal dimension theory. The closure \(F\) of the projection of that frontier onto the evaluation coordinates also has dimension less than \(d\). If \(M\in\overline{\mathcal O}\setminus\mathcal O\) in the Hausdorff topology on full-dimensional compact bodies, pass to a convergent subsequence of norm-one representatives \(A_j\in T\) of its approximants. The evaluations converge to the corresponding support evaluations of \(M\). The limiting tuple cannot belong to the graph since if its matrix belonged to \(T\) its denominator would be positive on \(K\) and its image would be \(M\). Thus the evaluation of \(M\) belongs to \(F\). Some point of \(H_0(T)\) lies outside \(F\), so \(\mathcal O\) has nonempty interior relative to its closure. A projectivity sending one bounded compact body to another acts as a local homeomorphism near the first body in the affine Hausdorff topology: both denominators are uniformly separated from zero on sufficiently small neighborhoods of the respective bodies. It preserves the orbit locally, hence translates this relative open piece to give a neighborhood of any orbit point. The orbit is locally closed. Elementary equivalence places each of \(K,L\) in the closure of the other's bounded orbit, by the same rational approximation argument as above using only the body coordinate. The local homeomorphism property gives equality of their orbit closures, and the orbit of \(L\) must meet the relatively open orbit of \(K\). The open-body case again follows by interpreting the closure.

\subsection{Application to the lacunary counterexamples}
The expansion of the real field by \(X_a\) in the lacunary construction is \(d\)-minimal, even if arbitrary relations on its finite powers are added on the discrete sort. For this statement no decidability is claimed in the presence of arbitrary relations. The real-quantifier elimination proof is unchanged, since those extra atoms are independent of the real variable being eliminated. Fix a formula with one free real variable and any further parameters, and after elimination of its other real variables consider each polynomial atom as a univariate polynomial whose coefficient vector is \(P(s)\), a real polynomial vector of the discrete tuple \(s\). Let \(Z_P\) be the real roots of all nonzero such polynomials. The boundary of the set defined by the formula is contained in the union of the \(\overline{Z_P}\); off this closed set every evaluated polynomial has constant sign within each complementary interval, and hence so does the truth value, even in the presence of discrete quantifiers.

If the discrete-variable degree of \(P\) is \(D\), then \((Z_P)'\) is contained in the union of the \(Z_R\) for the finitely many positive-order iterated directional derivatives \(R\) of \(P\) occurring in the polynomial bound. In fact, for a convergent sequence of distinct roots, selecting corresponding evaluated polynomials and discarding ineffective top digits cannot leave bounded top digit indices on any infinite subsequence, since then only finitely many different polynomials and hence finitely many roots would occur. Along top indices tending to infinity, the first reduction of normalized coefficient vectors therefore uses a positive-order derivative; the induction in the polynomial bound then produces a nonzero evaluated derivative giving the limiting root. Every resulting derivative has degree strictly less than \(D\). The derived set of a finite union is the union of the derived sets, and \((\overline{Z_P})'=(Z_P)'\). Thus each boundary has finite derived-set rank bounded in terms of the degrees of the finitely many atoms, uniformly in the parameters. Peeling off successive isolated sets of the boundary shows that the original set is its interior together with finitely many discrete sets. Each fixed finite-rank assertion is first-order expressible and transfers to elementary extensions. This is \(d\)-minimality. In particular adding the definable convex body predicate preserves it, and the second outcome of the dichotomy really occurs under the stated \(d\)-minimal assumption.

\noindent AI tools used: ChatGPT
\end{document}